\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={A universal power lower bound for Hölder extension moduli}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ee}{\mathsf e^\theta}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left\lvert #1\right\rvert}
\title{A universal power lower bound for\\ H\"older extension moduli}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
For every $0<\theta\le 1$, the worst loss in extending Banach-valued
$\theta$-H\"older maps from subsets of an $n$-dimensional real normed space
is at least $n^{\theta/8}/192$. A separate construction gives a uniform
strict gap above one in every normed plane. Together these bounds give a
positive answer to Conjecture 106 of Naor, with leading constant one.
The large-dimensional example uses a cube and a separated perturbation of
its vertices. The planar example for small $\theta$ uses a normalized
distance kernel on an ellipse.
\end{abstract}

\section{The assertion}
For a nonempty subset $A$ of a real normed space $X$ and a map $f$ from
$A$ to a real Banach space $Z$, write
\[
 [f]_{\theta,A}=\sup_{x,y\in A,\ x\ne y}
 \frac{\norm{f(x)-f(y)}_Z}{\norm{x-y}_X^\theta},
\]
with value zero on singletons. We call $K\ge 1$ admissible if for every such
$A,Z,f$ with $[f]_{\theta,A}<\infty$ there exists $F:X\to Z$ extending
$f$ with $[F]_{\theta,X}\le K[f]_{\theta,A}$. Write $\ee(X)$ for the
infimum of the admissible constants. The superscript indicates that we
raise the source distance to the power $\theta$.

\begin{theorem}\label{thm:main}
For every $0<\theta\le1$ there exists $c(\theta)>0$ such that
every $n$-dimensional real normed space $X$, $n\ge1$, satisfies
\[
 \ee(X)\ge n^{c(\theta)} .
\]
\end{theorem}

Naor posed this question in \cite[Conjecture 106, p.~57]{Naor}.
We first give a lower bound with a constant factor by testing an extension
at the vertices of a cube. For this test, unit edge lengths and a lower
bound on longer diagonals suffice. We then prove $\ee(X)\ge b_\theta$
for a constant $b_\theta>1$ when $n\ge2$ by testing an extension at a single point.

\section{A cube with long diagonals}
Write $|\cdot|$ for a Euclidean norm. For an $n$-dimensional $X$ let
$H=\R^n$ be Euclidean and fix an isomorphism $B:H\to X$. Choose a
linear contraction $T:X\to H$ maximizing $|\det(TB)|$.
The unit ball in the space of linear operators is compact and the
determinant is continuous. A small positive multiple of $B^{-1}$ gives
a positive value, so $T$ is invertible. In particular, for any linear
$D:H\to H$,
\begin{equation}\label{eq:extremal}
 \det D>1\ \Longrightarrow\ \norm{DT}>1,\qquad
 \det D=1\ \Longrightarrow\ \norm{DT}\ge1.
\end{equation}
Indeed, in the second case a strict contraction $DT$ could be dilated slightly to improve the determinant.

\begin{lemma}\label{lem:lower}
If $m\ge1$ is an integer and $n\ge256m^2$, then there are unit vectors
$v_1,\ldots,v_m$ in $X$ such that, for all $s\in\R^m$,
\[
 \norm{\sum_{i=1}^m s_i v_i}_X\ge\frac14\left(\sum_{i=1}^m s_i^2\right)^{1/2}.
\]
\end{lemma}

\begin{proof}
Let $V\subset H$ have dimension $d\le m$ and let $P$ denote orthogonal
projection onto $V$. Put
\[
 a=1+\frac1{64m},\qquad D=\tfrac12 P+a(I-P).
\]
Since $n-d\ge128m^2$, Bernoulli's inequality gives
\[
 \det D=2^{-d}a^{n-d}\ge2^{-m}(a^{128m})^m\ge(3/2)^m>1.
\]
By \eqref{eq:extremal} there is a unit vector $v\in X$ such that
$|DTv|>1$. For $p=PTv$ and $q=(I-P)Tv$ we have
\[
 |p|^2+|q|^2\le1,\qquad
 1<\tfrac14|p|^2+a^2|q|^2\le a^2-(a^2-\tfrac14)|p|^2.
\]
As $a\le3/2$, we have $a^2-1\le3/(64m)$ and $a^2-1/4\ge3/4$.
Thus $|p|^2<1/(16m)$, and $1<1/4+(9/4)|q|^2$ gives $|q|>1/2$.

At step $i$ use $V=\operatorname{span}\{q_1,\ldots,q_{i-1}\}$,
starting with the zero subspace, and write $Tv_i=p_i+q_i$ as above.
The $q_i$ are pairwise orthogonal. Consequently
\[
 \norm{\sum_i s_i v_i}_X
 \ge \abs{\sum_i s_i q_i}-\sum_i |s_i|\,|p_i|
 \ge \left(\frac12-\Big(\sum_i|p_i|^2\Big)^{1/2}\right)|s|
 \ge\frac14 |s|.\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:large}
For every $n\ge1$ and every $n$-dimensional real normed space $X$,
\[
 \ee(X)\ge \frac{n^{\theta/8}}{192}.
\]
\end{proposition}

\begin{proof}
First suppose $n\ge256m^2$ for an integer $m\ge1$. For
$x\in Q=\{0,1\}^m$ set
\[
 b_x=\sum_i x_i v_i,\qquad r=m^{1/4},
\]
using Lemma~\ref{lem:lower}. If $x,y$ differ in $h$ coordinates, then
$\norm{b_x-b_y}_X\ge\sqrt h/4$. When $h=1$ this distance is exactly one.

For each $x\in Q$ choose a point $a_x$ in the ball of radius $r$ about
$b_x$ so that distinct chosen points are at least $r/2$ apart. To do
this, choose them in any order. At each step fewer than $2^m$ balls of
radius $r/2$ are excluded. By translation and dilation of Lebesgue volume
their total volume is less than $2^{m-n}\le1$ times the volume of the
candidate ball. For distinct $x,y$ it follows that
\begin{equation}\label{eq:terminals}
 D=\norm{a_x-a_y}_X\ge r/2,\qquad
 \sqrt h\le4\norm{b_x-b_y}_X\le4D+8r\le20D .
\end{equation}

Take $Z=\R^m$ with the norm
\[
 \norm{u}_Z=\max\{m^{\theta/2-1}\norm{u}_1,\ r^\theta\norm{u}_\infty\}.
\]
It is a real Banach space. Define $f(a_x)=x$ on the set of chosen points.
Since $m^{\theta/2-1}h\le h^{\theta/2}$ for $1\le h\le m$,
\eqref{eq:terminals} gives $[f]_\theta\le20^\theta\le20$.
For an admissible $K$, take an extension $F$ with seminorm at most
$L=20K$, and set $g(x)=F(b_x)$. Denote by $x^{(i)}$ the result of
flipping coordinate $i$ of $x$. The two parts of the target norm imply
\[
 \frac1m\sum_i |g_i(x)-x_i|\le Lr^\theta m^{-\theta/2},\qquad
 |g_i(x)-g_i(x^{(i)})|\le Lr^{-\theta}.
\]
Average the inequality
\[
 1\le |x_i-g_i(x)|+
 |g_i(x)-g_i(x^{(i)})|+
 |g_i(x^{(i)})-x_i^{(i)}|
\]
uniformly over $(x,i)$. Each flip permutes $Q$, so the first and last
terms have the same average. Thus $1\le 3L m^{-\theta/4}$, or
$K\ge m^{\theta/4}/60$.

For $n\ge256$ take $m=\lfloor\sqrt n/16\rfloor\ge\sqrt n/32$.
Since $60\cdot32^{\theta/4}\le192$, this proves the claimed bound
after taking the infimum. For $1\le n<256$ use $\ee(X)\ge1$.
\end{proof}

\section{A strict gap on every plane}

We give a test for the loss at the origin. Let $S\subset X\setminus\{0\}$
be a nonempty compact set carrying a probability measure $\nu$.
Suppose a continuous $g:S\times S\to\R$ satisfies
\begin{equation}\label{eq:test}
 g(x,x)=0,\qquad |g(x,y)-g(x,z)|\le\norm{y-z}_X^\theta,\qquad
 \int_S g(x,y)\,d\nu(x)=M
\end{equation}
for every $x,y,z\in S$, with $M$ independent of $y$.
The functions of mean zero in $C(S,\R)$ form a closed subspace $Z$
with the supremum norm. The map $f(y)=g(\cdot,y)-M$ takes values in
this Banach space and has seminorm at most one. For any admissible $K$
an extension $F$ with seminorm at most $K$ gives
\[
 F(0)(y)\le f(y)(y)+K\norm{y}_X^\theta=-M+K\norm{y}_X^\theta.
\]
Integration in $y$ and passage to the infimum give
\begin{equation}\label{eq:gap}
 \ee(X)\ge\frac{M}{\int_S \norm{y}_X^\theta\,d\nu(y)}.
\end{equation}

Fix any two-dimensional subspace $Y\subset X$, and write $\norm{\cdot}$
for its inherited norm. All test sets below lie in $Y$.

\begin{lemma}\label{lem:position}
There are Euclidean coordinates on $Y$ in which
$|z|\le\norm{z}\le\sqrt2\,|z|$.
\end{lemma}

\begin{proof}
Apply the choice of $T$ in \eqref{eq:extremal} to $Y$ and use $T$
as the coordinate map. The image $C=T(B_Y)$ of the closed unit ball lies in the Euclidean
unit disk. For a Euclidean unit vector $u$ let
$h=\max_{z\in C}|\langle z,u\rangle|$. If $h^2<1/2$, choose $a>1$
close enough to one that $(1+a^2)h^2<1$. The operator $D$ scaling
$\R u$ by $a$ and its orthogonal complement by $1/a$ has determinant one.
For every $z\in C$,
\[
 |Dz|^2\le a^2h^2+a^{-2}(1-h^2)<1.
\]
This contradicts \eqref{eq:extremal}. Thus the support function of the
symmetric convex body $C$ is at least $1/\sqrt2$ in every unit direction.
By separation, $C$ contains the disk of radius $1/\sqrt2$, as required.
\end{proof}

\begin{proposition}\label{prop:gap}
For each $0<\theta\le1$ there exists $b_\theta>1$ such that $\ee(X)\ge b_\theta$ for every $n\ge2$.
\end{proposition}

\begin{proof}
\emph{The case $2/3<\theta\le1$.}
Fix a unit vector $x\in Y$. As $y$ runs along the norm unit circle from
$x$ to $-x$, the continuous function $\norm{x+y}-\norm{x-y}$ changes
sign. Thus we may arrange $\norm{x+y}=\norm{x-y}=\ell>0$.
If $\ell<\sqrt2$, replace $x,y$ by $(x+y)/\ell,(x-y)/\ell$.
The common length becomes $2/\ell>\sqrt2$.
Use the uniform probability on $S=\{x,-x,y,-y\}$ and take
$g(v,w)=\norm{v-w}^\theta$. Subadditivity of $t^\theta$ on the positive
half-line gives the difference inequality in \eqref{eq:test}.
Every column has mean $(2^\theta+2\ell^\theta)/4$. By \eqref{eq:gap}
we obtain $\ee(X)\ge b_\theta:=(2^\theta+2\cdot2^{\theta/2})/4>1$,
where the last inequality follows from $\sqrt[3]2>5/4$.

\medskip
\noindent\emph{The case $0<\theta\le2/3$.}
In the coordinates of Lemma~\ref{lem:position}, take
$e_t=(\cos t,\sin t)$, $S=\{e_t:t\in\R\}$ and normalized angular
measure $\nu$ on $S$. Write
\[
 A(u)=\norm{e_u}^\theta,\qquad a=2^{\theta/2},\qquad
 \bar A=\frac1\pi\int_0^\pi A(u)\,du,\qquad
 U(t)=\int_S\norm{x-e_t}^\theta\,d\nu(x).
\]
Then $1\le A\le a$ and $A$ is $\pi$-periodic. The identity
$e_s-e_t=2\sin((s-t)/2)e_{(s+t)/2+\pi/2}$ and a change of variables give
\begin{equation}\label{eq:kernel}
 U(t)=\frac1\pi\int_0^\pi A(u)k(u-t)\,du,\qquad
 k(v)=(2|\cos v|)^\theta .
\end{equation}
We show that every column mean $U(t)$ exceeds $\bar A$ by a uniform
amount, then rescale each column to give them all the same mean.

\medskip
\noindent\emph{The excess of the column means.}
Write $\E$ for the average in $u$ on $[0,\pi]$ and let
\[
 J=(2|\cos u|)^\theta,\quad H=(2|\sin u|)^\theta,\quad
 B(v)=(v-1)+(a-1)\min\{v-1,0\}.
\]
Since $1\le A\le a$, we have $A(u)(v-1)\ge B(v)$ for all $v$.
By \eqref{eq:kernel} and periodicity,
\begin{equation}\label{eq:excess}
 U(t)-\bar A\ge\E B(J)=:\varepsilon_\theta.
\end{equation}
We claim $\varepsilon_\theta>0$. Pointwise,
\begin{equation}\label{eq:pair}
 B(J)+B(H)\ge 2(\sqrt{JH}-1).
\end{equation}
If $J,H\ge1$ this follows from $(\sqrt J-\sqrt H)^2\ge0$.
If $J<1$ then $H\ge3^{\theta/2}>a$, so
\[
 (\sqrt J-\sqrt H)^2-(a-1)(1-J)
 >(\sqrt J-\sqrt a)^2-(a-1)(1-J)
 =(1-\sqrt{aJ})^2\ge0.
\]
This also proves strictness on a set of positive measure.
The case $H<1$ follows by symmetry.

The variables $J,H$ have the same distribution. By the double-angle formula,
\[
 \sqrt{JH}=(2|\sin 2u|)^{\theta/2},\qquad \E\log(2|\sin 2u|)=0.
\]
To see the second equality, note that $\log|\sin u|$, $\log|\cos u|$
and $\log|\sin 2u|$ have the same average by periodicity and substitution.
They are integrable since their singularities are logarithmic.
Apply $\sin 2u=2\sin u\cos u$ to compute this common average as $-\log2$.
Jensen's inequality thus gives $\E\sqrt{JH}\ge1$.
Averaging \eqref{eq:pair} yields
$\varepsilon_\theta>\E\sqrt{JH}-1\ge0$.

\medskip
\noindent\emph{The cost of normalization.}
Put $M=\min_t U(t)$, $\alpha(e_t)=M/U(t)$. These are well defined by
continuity, periodicity and \eqref{eq:excess}, and $M\ge1$.
For $y=e_s$, $z=e_t$, write $r=\norm{y-z}$ and $D=2\sqrt2$,
an upper bound on the diameter of $S$. As $\cos(u-s)=\langle e_u,y\rangle$,
\[
 |k(u-s)-k(u-t)|\le 2^\theta|\langle e_u,y-z\rangle|^\theta
 \le (2r)^\theta .
\]
In the difference of the two integrals \eqref{eq:kernel} we may subtract
$(1+a)/2$ from $A$, since the translates of $k$ have equal integrals.
It follows that
\begin{align}
 |\alpha(y)-\alpha(z)|
 &\le |U(s)-U(t)|\le(a-1)2^{\theta-1}r^\theta \notag\\
 &\le(2-2^\theta)(r/D)^\theta.\label{eq:weight}
\end{align}
Indeed, $(a-1)2^{5\theta/2-1}$ increases with $\theta$, while
$2-2^\theta$ decreases, and the two coincide at $\theta=2/3$.

Set $g(x,y)=\alpha(y)\norm{x-y}^\theta$. This continuous kernel has
zero diagonal and constant column mean $M$. To check the remaining
condition of \eqref{eq:test}, put $b=\norm{x-z}$. Since $0<\alpha\le1$
and $b,r\le D$, \eqref{eq:weight} gives
\begin{align*}
 g(x,y)-g(x,z)
 &\le\alpha(y)((b+r)^\theta-b^\theta)+|\alpha(y)-\alpha(z)|b^\theta\\
 &\le(b+r)^\theta-b^\theta+(2-2^\theta)\min\{b^\theta,r^\theta\}\\
 &\le r^\theta .
\end{align*}
For the last inequality, when $br>0$ use the fact that
$(v+1)^\theta-v^\theta$ is nonincreasing on $[1,\infty)$ with
$v=\max(b,r)/\min(b,r)$. When $br=0$ it holds directly.
Interchanging $y,z$ proves the absolute value bound. Finally
\eqref{eq:gap} and \eqref{eq:excess} yield
\[
 \ee(X)\ge\frac{M}{\bar A}
 \ge1+\frac{\varepsilon_\theta}{\bar A}
 \ge1+\frac{\varepsilon_\theta}{a}=:b_\theta>1.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $n\ge2$ put $\lambda=\log b_\theta/(\log b_\theta+\log192)$.
By Propositions~\ref{prop:large} and~\ref{prop:gap},
\[
 \ee(X)\ge
 b_\theta^{1-\lambda}\left(\frac{n^{\theta/8}}{192}\right)^\lambda
 =n^{\lambda\theta/8}.
\]
Thus we may take $c(\theta)=\lambda\theta/8>0$. For $n=1$, the lower bound is one by definition.
\end{proof}

\section*{Scope of the formalization}
The accompanying Lean~4 project formalizes Theorem~\ref{thm:main}.
Its main declaration is \texttt{Holder.naor\_106}. The proof treats the
source and target as real normed spaces and assumes completeness of the
target. It uses the cube construction and the planar tests above. On the
ellipse it takes $M=\bar A+\varepsilon_\theta$ in place of $\min U$.
The same argument applies because $1<M\le U(t)$ for every $t$.
In the four-point case it uses the uniform lower bound $65/64$
from $\sqrt[3]2>5/4$.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed all proofs, wrote the manuscript
and the Lean code, and conducted the internal reviews.
There has been no independent human verification.

\end{document}